\pdfoutput=1
\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage[margin=1in]{geometry}
\usepackage{amsmath,amssymb,amsthm,booktabs}
\usepackage[shortlabels]{enumitem}
\usepackage[hidelinks]{hyperref}
\setlist{itemsep=1pt,topsep=3pt}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}

\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\Pb}{\mathbb P}
\newcommand{\eps}{\varepsilon}
\newcommand{\one}{\mathbf 1}
\newcommand{\tw}{T}
\newcommand{\norm}[1]{\lVert #1\rVert_1}

\title{The $L^1$ Mixing Time of Repeated Averages\\ on Graphs of Unequal Degrees}
\hypersetup{pdftitle={The L1 Mixing Time of Repeated Averages on Graphs of Unequal Degrees},pdfauthor={Sebastian Senge}}
\author{Sebastian Senge\\ Independent Researcher}
\date{}

\begin{document}
\maketitle

\begin{abstract}
In each step of the repeated averages process on a connected graph with $n$ vertices and edge set $E$, a uniformly random edge is chosen and the values at its two ends are replaced by their average. Let $t_\eps$ be the number of steps after which the expected $L^1$ distance to the constant vector is at most $\eps$, from the worst start of $L^1$ norm $1$, and let $\gamma=|E|/\lambda_2$, where $\lambda_2$ is the spectral gap of the Laplacian. It is known that $t_\eps\le C_\eps\,\gamma\log n$, and it was conjectured that $t_\eps$ has the order $\max\{\gamma,n\log n\}$. On the hypercube $t_\eps$ is larger than this by a factor of order $\log\log n$. We show:
\begin{itemize}[leftmargin=1.5em]
\item There are graphs on which $t_\eps$ has the order $\gamma\log n$ while $\gamma$ is much larger than $n\log n$. So $t_\eps$ can be larger than $\max\{\gamma,n\log n\}$ by a factor of order $\log n$, the largest factor possible.
\item This also happens on graphs with all degrees at most $3$, and there $\gamma$ can have the order of any power of $n$ with an exponent strictly between $1$ and $3$.
\item Replacing $\gamma$ by the mixing time $\tw_\eps$ of the random walk that describes the mean of the process does not give the right order either: there are graphs on which $\tw_\eps$ and $\gamma$ have the same order, much larger than $n\log n$, and $t_\eps$ has the order $\gamma\log n$.
\end{itemize}
The last result uses that one averaging step raises the entropy of a mass by at most one bit per unit of mass that takes part in it.
\end{abstract}

\section{Introduction}
Let $G$ be a connected simple graph with $n\ge2$ vertices, edge set $E$, Laplacian $L=D-A$ and smallest positive Laplacian eigenvalue $\lambda_2$. Put $\gamma=|E|/\lambda_2$. The \emph{repeated averages process} starts from a vector $v(0)\in\R^n$. In each step a uniformly random edge is chosen, and the values at both of its ends are replaced by their average. The sum of the values is preserved, and $v(t)$ converges to the constant vector $\bar v$ with the same sum. Let
\[
t_\eps=\min\bigl\{t:\ \E\norm{v(t)-\bar v}\le\eps\ \text{ for all } v(0) \text{ with } \norm{v(0)}=1\bigr\}.
\]
In \cite{MSW} it is proved that $t_\eps\ge\frac{1-\eps}{2\log2}\,n\log n-O(n)$, and a theorem there implies
\begin{equation}\label{U}
t_\eps\le4\gamma\bigl(\log n+\log(1/\eps)\bigr).
\end{equation}
Conjecture~1 of \cite{MSW} states that $t_\eps$ has the order $\max\{\gamma,n\log n\}$, with constants that depend on $\eps$. It agrees with the known orders on complete graphs, stars, cycles, dumbbell graphs and expanders of bounded degree. In \cite{CQS} the process on the hypercube is analysed precisely, and it is noted there that this example seems to contradict the conjecture: the factor between $t_\eps$ and $\max\{\gamma,n\log n\}$ has the order $\log\log n$. A second conjecture of \cite{MSW}, on the mixing time from $L^2$ to $L^1$, is answered in \cite{Gu}.

By \eqref{U} no graph can exceed the conjectured order by more than a factor of order $\log n$. We show that this factor occurs.

The mean of the process is a Markov chain. With $p=1/(2|E|)$ and $M=I-pL$ one has $\E v(t)=M^tv(0)$, and $M$ is the transition matrix of the walk that crosses each edge at its current vertex with probability $p$ per step. Let
\[
\tw_\eps=\min\bigl\{t:\ \max_x\norm{M^te_x-\tfrac1n\one}\le\eps\bigr\}
\]
be its mixing time. For all starts $x$ and all vertex sets $S$, Jensen's inequality gives
\begin{equation}\label{J}
\E\norm{v(t)-\tfrac1n\one}\ \ge\ \norm{M^te_x-\tfrac1n\one}\ \ge\ 2\bigl(\Pb_x(X_t\in S)-|S|/n\bigr),\qquad v(0)=e_x,
\end{equation}
where $X$ is the walk. So $t_\eps\ge\tw_\eps$. Since $\tw_\eps$ has the right order on the hypercube \cite{CQS}, one can ask whether $\max\{\tw_\eps,n\log n\}$ is the right order on all graphs. It is not.

\begin{theorem}\label{t1}
For $h\ge1$ let $G_h$ be the binary tree of depth $h$ with $m=2^h$ leaves, together with a complete graph on $m$ further vertices and a perfect matching between the leaves and these vertices. Then $n=3m-1$ and
\begin{enumerate}[(a)]
\item $1/8\le\lambda_2\le2n/(n-1)$, so $\gamma$ has the order $|E|$, that is $n^2$;
\item for $0<\eta<1$ and $t\le(1-\eta)|E|h$, from the root, $\E\norm{v(t)-\bar v}\ge2\bigl(1-\tfrac{4}{\eta^2h}-2^{-\eta h/2}\bigr)$.
\end{enumerate}
Hence for every fixed $\eps\in(0,2)$ the time $t_\eps$ has the exact order $\gamma\log n$.
\end{theorem}

\begin{theorem}\label{t2}
Let $H$ be a connected simple cubic graph with $m$ vertices and spectral gap $\lambda$, and let $G$ be $H$ with every edge replaced by a path of $l\ge2$ edges. Then $n=m+\frac32m(l-1)$, $|E|=\frac32ml$, all degrees are at most $3$, and
\begin{enumerate}[(a)]
\item $\dfrac{1}{l^2(1+7/\lambda)}\le\lambda_2(G)\le\dfrac{\pi^2}{l^2}$;
\item for every integer $r\ge1$ and $t\le|E|l^2r/12$, from a vertex of $H$, $\E\norm{v(t)-\bar v}\ge2\bigl(1-\tfrac4r-\tfrac{3\cdot2^r}{m}\bigr)$.
\end{enumerate}
Let $H$ run through an expander family and let $l=\lceil m^\beta\rceil$ with a fixed $\beta>0$. Then $\gamma$ has the order $n^{1+2\beta/(1+\beta)}$, and for every fixed $\eps\in(0,2)$ the time $t_\eps$ has the exact order $\gamma\log n$.
\end{theorem}
The exponent $1+2\beta/(1+\beta)$ takes every value in $(1,3)$. For bounded degree and $\lambda_2$ bounded below, $\gamma$ has the order $n$, and $t_\eps$ has the order $n\log n$ for $\eps<1$ by \cite{MSW} and \eqref{U}. So $\lambda_2\to0$ is needed in Theorem~\ref{t2}.

\begin{theorem}\label{t3}
For $q\ge3$ and $s=\lceil q^{3/4}\rceil$ let $A=[q]\times[q]$, with two points adjacent if they agree in exactly one coordinate, and let $B$ be a complete graph on $q$ groups of $s$ vertices each, where every vertex of group $i$ is joined to all points of the row $\{i\}\times[q]$. As $q\to\infty$, for every fixed $\eps\in(0,2)$:
\begin{enumerate}[(a)]
\item $q/3\le\lambda_2\le6q$, and $|E|$ has the order $q^{7/2}$, so $\gamma$ has the order $q^{5/2}$;
\item $\tw_\eps$ has the order $|E|/q$ as well;
\item $n\log n$ has the order $q^2\log q$, which is $o(\gamma)$;
\item $t_\eps$ has the exact order $\gamma\log n$.
\end{enumerate}
In particular $t_\eps/\max\{\gamma,\tw_\eps,n\log n\}\ge c_\eps\log n$.
\end{theorem}

Table~\ref{tab} compares the orders. Theorem~\ref{t3} uses very unequal degrees. Whether $\max\{\tw_\eps,n\log n\}$ is the right order on regular graphs is open, as is a formula for all graphs.

\begin{table}[ht]
\centering
\begin{tabular}{@{}lccc@{}}
\toprule
Graph & $\max\{\gamma,n\log n\}$ & $\max\{\tw_\eps,n\log n\}$ & $t_\eps$\\
\midrule
Hypercube \cite{CQS} & $n\log n$ & $n\log n\,\log\log n$ & $n\log n\,\log\log n$\\
Theorem~\ref{t1} & $n^2$ & $n^2\log n$ & $n^2\log n$\\
Theorem~\ref{t2}, $1<\alpha<3$ & $n^{\alpha}$ & $n^{\alpha}\log n$ & $n^{\alpha}\log n$\\
Theorem~\ref{t3} & $n^{5/4}$ & $n^{5/4}$ & $n^{5/4}\log n$\\
\bottomrule
\end{tabular}
\caption{Orders of magnitude for fixed small $\eps$.}\label{tab}
\end{table}

\paragraph{Idea.} In Theorems~\ref{t1} and~\ref{t2} the walk itself is slow. It needs of the order of $\log n$ stages, each of length $\gamma$, before it has seen a positive fraction of the graph, while $\gamma$ accounts for one stage. In Theorem~\ref{t3} the walk is fast, because one jump from a vertex with $q$ neighbours gives up to $\log q$ units of entropy. An averaging step gives at most one bit per unit of mass. Most vertices lie in $A$, where each edge is chosen rarely, since most edges lie in the small set $B$. So about $\log n$ updates per vertex are needed in $A$, each after a waiting time of order $|E|/q$.

\section{Proof of Theorem~\ref{t1}}
\textbf{(a)} The root has degree $2$, and $\lambda_2\le\frac n{n-1}\min\deg$ by the test function $e_x-\frac1n\one$. For the lower bound let $f$ be a function on the vertices, $a$ its mean on the complete graph $K$ and $g=f-a$. Let $Q_T,Q_M,Q_K$ be the sums of $(f(x)-f(y))^2$ over the edges of the tree, the matching and $K$. Then $\sum_Kg^2\le Q_K/m$, and the sum $S_h$ of $g^2$ over the leaves is at most $2Q_M+2Q_K/m$. Let $S_k$ be the sum of $g^2$ over the vertices of depth $k$. If $v$ has the children $c_1,c_2$, then $g(v)$ is the mean of $g(c_i)$ minus the mean of $g(c_i)-g(v)$, so
\[
g(v)^2\le\tfrac32\cdot\tfrac12\sum_ig(c_i)^2+3\cdot\tfrac12\sum_i(g(c_i)-g(v))^2 .
\]
Hence $S_k\le\frac34S_{k+1}+\frac32Q_{k,k+1}$, where $Q_{k,k+1}$ belongs to the edges between depths $k$ and $k+1$. Summing over $k<h$ gives $S-S_h\le\frac34S+\frac32Q_T$ for $S=\sum_kS_k$, so $S\le4S_h+6Q_T$. In total
\[
\sum g^2\le6Q_T+8Q_M+\tfrac9mQ_K\le8(Q_T+Q_M+Q_K),
\]
as $m\ge2$. The sum of squared deviations of $f$ from its mean is at most $\sum g^2$, so $\lambda_2\ge1/8$.

\textbf{(b)} Give the vertices of $K$ the depth $h+1$. From a vertex of the tree the depth rises with probability at most $2p=1/|E|$ per step. So the event that the depth at time $t$ exceeds $j\le h$ has at most the probability that a binomial variable $N$ with parameters $t$ and $1/|E|$ exceeds $j$. Here $N$ has mean at most $(1-\eta)h$ and variance at most $h$, and Chebyshev's inequality gives $\Pb(N\ge(1-\eta/2)h)\le4/(\eta^2h)$. The set $S$ of vertices of depth at most $(1-\eta/2)h$ has at most $2^{(1-\eta/2)h+1}$ elements, and $n\ge2\cdot2^h$. So $|S|/n\le2^{-\eta h/2}$, and \eqref{J} gives the claim.

The last statement follows with \eqref{U}, since $h$ has the order $\log n$ and the bound in (b) tends to $2$ for fixed $\eta$.\qed

\section{Proof of Theorem~\ref{t2}}
\textbf{(a)} Take two disjoint edges of $H$ and on each of their paths the function $\sin(\pi i/l)$ of the position $i$. The two functions have disjoint supports without edges between them, and Rayleigh quotient $2-2\cos(\pi/l)\le\pi^2/l^2$. The min-max principle gives the upper bound. For the lower bound let $f$ have energy $Q=\sum_{xy\in E}(f(x)-f(y))^2$, and let $a$ be the mean of $f$ over the vertices of $H$. By the Cauchy-Schwarz inequality on each path, the energy of the restriction of $f$ on $H$ is at most $lQ$, so $\sum_{u\in H}(f(u)-a)^2\le lQ/\lambda$. Orient the edges of $H$. The $i$-th interior vertex $x$ of a path $P$ that starts at $u$ satisfies $(f(x)-a)^2\le2i\,Q_P+2(f(u)-a)^2$, where $Q_P$ is the energy on $P$. Summing over $i<l$ and over all paths, at most three per vertex $u$, gives at most $l^2Q+6l\cdot lQ/\lambda$. Together $\sum(f-a)^2\le l^2Q(1+7/\lambda)$.

\textbf{(b)} Start at a vertex $u$ of $H$. Let $R$ be the distance from $u$ and $\tau$ the time at which one of the three neighbours of $u$ in $H$ is reached. Before $\tau$ the expected change of $R^2$ per step is $2p$ if $R>0$ and $3p$ if $R=0$. So
\[
\Pb(\tau\le\theta)\le\frac{\E R^2_{\min(\tau,\theta)}}{l^2}\le\frac{3p\theta}{l^2}=\frac12\qquad\text{for }\theta=\tfrac13|E|l^2.
\]
By the strong Markov property the times $\tau_1,\tau_2,\dots$ between visits to new vertices of $H$ are independent and identically distributed. Suppose that $r$ such transitions happen by the time $t\le r\theta/4$. Then at most $r/4$ of $\tau_1,\dots,\tau_r$ exceed $\theta$, while each exceeds it with probability at least $1/2$. By Chebyshev's inequality this has probability at most $(r/4)/(r/4)^2=4/r$. Otherwise the last visited vertex of $H$ has distance at most $r-1$ in $H$ from the start, so it is one of at most $3\cdot2^{r-1}$ vertices, and $X_t$ is this vertex or lies inside one of its three paths. These positions form a set $S$ with $|S|\le3\cdot2^{r-1}(3l-2)$. Since $n=m(3l-1)/2$, we get $|S|/n\le3\cdot2^r/m$, and \eqref{J} gives the claim.

For the last statement take $r=\lfloor\frac12\log_2m\rfloor$. Then $t_\eps\ge(\frac1{24}-o(1))|E|l^2\log_2m$, and $|E|l^2$ has the order $\gamma$ by (a) and $\log m$ the order $\log n$. With \eqref{U} the order is exact. Finally $n$ has the order $m^{1+\beta}$ and $\gamma$ the order $nl^2$.\qed

\section{An entropy bound and the proof of Theorem~\ref{t3}}
\begin{lemma}\label{ent}
Let $A$ be a set of vertices such that every $y\in A$ has at most $d$ neighbours in $A$ and at most $s$ neighbours outside $A$. Then for $x\in A$, $v(0)=e_x$ and all $t$,
\[
\E\norm{v(t)-\bar v}\ \ge\ 2\Bigl(1-\frac{st}{2|E|}-\frac{(2d+s)\,t}{|E|\log_2n}-n^{-1/2}\Bigr).
\]
\end{lemma}
\begin{proof}
Define $w$ on $A$ by $w(0)=e_x$ and the following updates. An edge inside $A$ averages the values of $w$ at its ends. An edge from $y\in A$ to the outside replaces $w_y$ by $w_y/2$. All other edges do nothing. By induction $0\le w\le v$ on $A$. Let $W=\sum w_y\le1$. In expectation a step lowers $W$ by at most $sW/(2|E|)$, so $\E W(t)\ge1-\frac{st}{2|E|}$.

Let $H=-\sum w_y\log_2w_y\ge0$. Averaging two values with sum $z$ changes their contribution from at least $-z\log_2z$ to $z-z\log_2z$, so $H$ rises by at most $z$. An edge from $y$ to the outside changes $H$ by $\frac{w_y}2+\frac{w_y}2\log_2w_y\le\frac{w_y}2$. In expectation a step therefore raises $H$ by at most $(dW+\frac s2W)/|E|$, and $\E H(t)\le(d+\frac s2)\,t/|E|$.

Let $S=\{y\in A:w_y\ge n^{-1/2}\}$. Then $|S|\le n^{1/2}$. Outside $S$ one has $-\log_2w_y>\frac12\log_2n$, so $w(A\setminus S)\le2H/\log_2n$. Hence
\[
\norm{v-\bar v}\ge2\Bigl(v(S)-\frac{|S|}n\Bigr)\ge2\Bigl(W-\frac{2H}{\log_2n}-n^{-1/2}\Bigr),
\]
and the claim follows by taking expectations.
\end{proof}

\begin{proof}[Proof of Theorem~\ref{t3}]
Every $y\in A$ has $2(q-1)$ neighbours in $A$ and $s$ in $B$, and every $u\in B$ has $q$ neighbours in $A$. So $n=q^2+qs$ and $|E|=q^2(q-1)+q^2s+\frac12qs(qs-1)=(\frac12+o(1))q^2s^2$. This gives the order of $|E|$ and (c).

\textbf{(a)} We have $\lambda_2\le\frac n{n-1}\min\deg\le2(2(q-1)+s)\le6q$. The graph on $A$ is the Cartesian product of two complete graphs on $q$ vertices and has spectral gap $q$. Let $a$ be the mean of $f$ on $A$, and let $Q_A$ and $Q_{AB}$ be the energies of $f$ on the edges inside $A$ and between $A$ and $B$. Then $\sum_A(f-a)^2\le Q_A/q$. For $u$ in group $i$, averaging over row $i$ gives
\[
(f(u)-a)^2\le\frac2q\sum_j(f(u)-f(i,j))^2+\frac2q\sum_j(f(i,j)-a)^2 .
\]
The sum over $u\in B$ is at most $\frac2qQ_{AB}+\frac{2s}{q}\cdot\frac{Q_A}q\le\frac2q(Q_{AB}+Q_A)$. In total $\sum(f-a)^2$ is at most $3/q$ times the energy.

\textbf{(b)} For the upper bound describe the steps of the walk $X$ in $A$ as follows. With probability $qp$ the column is replaced by a uniform one, which may be the old one. With probability $qp$ the same happens to the row. With probability $sp$ the walk leaves to $B$. From $B$ it enters $A$ with probability $qp$ per step. Fix $K\ge1$, $N=\lceil K/(qp)\rceil$ and $t=2N$. From any start the walk is in $A$ at some time up to $N$, except with probability $e^{-K}$. In the next $N$ steps both coordinates are replaced unless $X$ leaves $A$, except with probability $2e^{-K}$. The probability to leave $A$ between the entry and time $t$ is at most $spt\le2(K+1)s/q$. The new coordinates are uniform and independent of the times of the replacements and of the exits. So the law of $X_t$ has $L^1$ distance at most $2(3e^{-K}+2(K+1)s/q)$ from the uniform law on $A$, which in turn has distance at most $2s/q$ from the uniform law on all vertices. Since $s/q\to0$, a large $K=K(\eps)$ gives distance at most $\eps$ for all large $q$, at time $t\le4K|E|/q+2$.

For the lower bound start at $x\in A$, which has at most $3q$ neighbours. The walk has not moved by time $t$ with probability at least $(1-\frac{3q}{2|E|})^t$. By \eqref{J} with $S=\{x\}$ the distance is at least $2(1-\frac{3q}{2|E|})^t-\frac2n$, so $\tw_\eps\ge c_\eps|E|/q$ for large $q$.

\textbf{(d)} Use Lemma~\ref{ent} with $d=2(q-1)$, so that $2d+s\le5q$. For $0<\eta<1$ and $t\le\eta|E|\log_2n/(5q)$ the third term is at most $\eta$, and the second is at most $\eta s\log_2n/(10q)$, which tends to $0$. So $\E\norm{v(t)-\bar v}\ge2(1-\eta-o(1))$. With $\eta<1-\eps/2$ this gives $t_\eps\ge c_\eps\frac{|E|}q\log n$, and \eqref{U} gives the matching upper bound.
\end{proof}

\section*{Numerical checks}
Scripts at \url{https://github.com/ssenge/LAIF/tree/main/laif/repeated-averages-mixing} compare the vertex and edge counts, the eigenvalue bounds and the lower bounds with exact computations on finite graphs, and the entropy bound with simulated averages. The factor $\log n$ of Theorem~\ref{t3} is not clearly visible at the sizes that were simulated ($q\le256$), and the statement rests on the proof.

\section*{Use of AI}
The results, the proofs and the text of this paper are products of an autoresearch workflow (LAIF) in which AI models, mostly from OpenAI, Anthropic and Google, searched for, derived, checked and wrote them. The author chose the problems and is responsible for the content.

\end{document}